\documentclass[11pt,a4paper,twoside]{article}
\usepackage[width=153mm,top=28mm,bottom=28mm,headheight=15pt,headsep=7.5mm,footskip=12mm,centering]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \input{glyphtounicode}
\fi
\usepackage{amsmath,amssymb,needspace,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Real degrees in the Selberg class},pdfauthor={Bodi Shaibat},
 pdfsubject={Analytic number theory. Preprint, version 1.0},
 pdfkeywords={Selberg class, degree, Dirichlet series, Euler products}}
\allowdisplaybreaks[1]
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\pub}[2]{\href{https://doi.org/#1}{#2}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -.7ex minus -.2ex}{1.35ex plus .25ex}{\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.7ex minus -.2ex}{1ex plus .2ex}{\normalfont\normalsize\bfseries\raggedright}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\l@section}[2]{\@dottedtocline{1}{0pt}{1.75em}{#1}{#2}}
\renewcommand{\tableofcontents}{\par\medskip\centerline{\normalsize\bfseries Contents}\smallskip\begingroup\small\@starttoc{toc}\endgroup}
\def\@begintheorem#1#2{\trivlist\item[\hskip\labelsep\bfseries #1\ #2.]\normalfont\ignorespaces}
\def\@opargbegintheorem#1#2#3{\trivlist\item[\hskip\labelsep\bfseries #1\ #2\ \normalfont(#3).]\normalfont\ignorespaces}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\head}[1]{\par\addvspace{.6\baselineskip}\Needspace{3\baselineskip}\noindent\textit{#1}\enspace\ignorespaces}
\newcommand{\qedsymbol}{\ensuremath{\square}}
\newcommand{\qed}{\unskip\nobreak\hfill\penalty50\hskip.4em\hbox{\qedsymbol}}
\newenvironment{proof}[1][Proof]{\par\addvspace{.48\baselineskip}\Needspace{2.9\baselineskip}\noindent\textit{#1.}\enspace\ignorespaces}{\ifhmode\qed\else\nobreak\noindent\hfill\qedsymbol\fi\par\addvspace{.55\baselineskip}}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{1.6em}\setlength{\rightmargin}{1.6em}\setlength{\parsep}{0pt}}\item\relax\small\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}
\newcommand{\Sel}{\mathcal S}
\newcommand{\HH}{\mathcal H}
\newcommand{\PP}{\mathcal P}
\newcommand{\T}{\mathcal T}
\newcommand{\B}{\mathcal B}
\newcommand{\K}{\mathcal K}
\newcommand{\eps}{\varepsilon}

\hypersetup{bookmarksdepth=2}
\newcommand{\hd}[1]{\Needspace{6\baselineskip}\section{#1}}
\newcommand{\result}[2]{\Needspace{#1\baselineskip}\pdfbookmark[2]{#2}{result.\arabic{section}.#1}}
\newcommand{\ev}{\operatorname{ev}_1}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Real degrees in the Selberg class}{opening}
\begin{center}
{\LARGE\bfseries Real degrees in the Selberg class\par}
\vspace{12pt}
{\large Bodi Shaibat\par}
\vspace{5pt}
{\small\itshape Preprint, version 1.0\quad $\cdot$\quad 18 December 2026\par}
\end{center}

\begin{abstract}
We propose a construction of entire functions in the ordinary Selberg
class of every real degree $d>60/13$. The coefficients are real and
completely multiplicative. The completion has one gamma factor and
sign $+1$. The main step is to recover a difference of two Gaussians
from its values at large primes. This includes the value at one, where
the Dirichlet coefficient is prescribed. A derivative identity relating dimensions $d$ and $d+2$ controls
the error of replacing a function by its mean over nearby primes.
We invert this error in a space that records the integer values
separately, then choose the prime coefficients by a contraction.
We work out the estimates for degree $11/2$.
\end{abstract}
\tableofcontents

\hd{The degree question}\label{intro}
Can a member of the Selberg class have degree $11/2$ and completely
multiplicative coefficients? At each prime the Euler factor would be
the reciprocal of a polynomial of degree at most one. The degree of
the function is twice the sum of the slopes in its gamma factors
at infinity.

The degree conjecture asserts that every member of the class has
integral degree. For degrees below two, \mbox{Kaczorowski} and
Perelli~\cite{KP} proved the conjecture. We propose a construction
in a different range. A single example of degree $11/2$ would
disprove the conjecture.

\result{8}{Theorem 1. Real degrees}
\begin{theorem}[proposed construction]\label{main}
For every real $d>60/13$ and all sufficiently large real $M$ there
is an entire member $F$ of the ordinary Selberg class of degree $d$.
Its completion is entire and satisfies
\[
  \Lambda(s)=(M\pi^{-d/2})^s\Gamma(ds/2)F(s)=\Lambda(1-s).
\]
The coefficients $a(n)$ are real and completely multiplicative.
They vanish at primes $p\le\sqrt M$ and satisfy $|a(p)|\ll p^{-\beta}$
for some $\beta>0$.
\end{theorem}

\vfill
\noindent\begin{minipage}{\linewidth}\footnotesize
\emph{2020 Mathematics Subject Classification.} Primary 11M41. Secondary 11N05.\par
\smallskip
\emph{Preparation and status.} Bodi Shaibat directed the research. OpenAI Codex developed
the argument and drafted the manuscript. ChatGPT revised parts of the proof and prepared
this edition. The proposed proof awaits independent specialist verification.
\end{minipage}
\par
\head{The ordinary class.}
We write $\Sel$ for the class of Dirichlet series
$F(s)=\sum_{n\ge1}a(n)n^{-s}$ with $a(1)=1$, absolutely convergent in
$\Re s>1$, subject to the following conditions. The coefficients
satisfy $a(n)\ll_\eps n^\eps$ for every $\eps>0$. For some nonnegative
integer $m$, the function $(s-1)^m F(s)$ is entire of finite order.
There is a completion
\[
  \Lambda(s)=Q^s\prod_{j=1}^r\Gamma(\lambda_j s+\mu_j)F(s),
  \qquad \Lambda(s)=\omega\overline{\Lambda(1-\bar s)},
\]
where $Q,\lambda_j>0$, $\Re\mu_j\ge0$ and $|\omega|=1$. Finally,
the branch of $\log F(s)$ tending to zero as $\Re s\to\infty$
has an absolutely convergent Dirichlet series in $\Re s>1$ supported
on prime powers, with coefficients $O(n^\theta)$ for some $\theta<1/2$.
We verify directly in Section~\ref{completion} that $2\sum_j\lambda_j$
is independent of the choice of completion for our functions.

\head{Relation to earlier work.}
Gu~\cite[Sections 5 and 6]{Gu} interpolates from prime values, inverts
the interpolation error and solves for the Euler factors by a contraction.
We use this strategy. In Gu's orthogonality examples the gamma degree is
integral and the local denominators have that degree. Here we prescribe
the gamma degree through an isometry in a real dimension and use one
arithmetic mean on each interval. Complete multiplicativity then reduces
the estimate for composites to a sum over tuples of primes.
We give the argument in full and use none of Gu's conclusions about
orthogonality or primitivity.

\head{The identity to be solved.}
Write $D=d/2$, $Y=\sqrt M$ and, for $x,t>0$, put
\begin{equation}\label{gauss}
 g_t(x)=\exp\{-\pi t(x/M)^{1/D}\},\qquad
 f_t(x)=g_t(x)-t^{-D}g_{1/t}(x).
\end{equation}
The Mellin integral of $g_t(n)$ against $t^{Ds}\,dt/t$ is
$(M\pi^{-D})^s\Gamma(Ds)n^{-s}$ for $\Re s>0$. Given the coefficient bounds of
Theorem~\ref{main}, it therefore suffices to choose \emph{one}
sequence such that
\begin{equation}\label{target}
  f_t(1)+\sum_{p>Y}a(p)f_t(p)
     +\sum_{\Omega(n)\ge2}a(n)f_t(n)=0\qquad(t>0),
\end{equation}
where $\Omega$ counts prime factors with multiplicity. The first term
is compulsory. The last sum is at least quadratic in the prime
coefficients. We must recover the values of $f_t$ at one and at
composites from the samples $f_t(p)$ with $p>Y$.

\head{Plan of the proof.}
We construct an isometry $\T$ for which $\T f_t=-f_t$.
A derivative estimate for $\T$ controls the error of replacing a
function by its mean over nearby primes. Inverting the resulting operator
gives a reconstruction map $\K$ with two distinct bounds. Evaluation at
one after reconstruction has small norm, which permits the contraction.
Its action on a single prime sample decays with the prime, which
controls each Euler factor. Section~\ref{completion} then recovers
the functional equation from \eqref{target}.

\head{Why the threshold occurs.}
Put $\ell(x)=1+\max(0,\log x)$. Fix real parameters
\begin{equation}\label{params}
 \max\{1/3,2/d\}<\rho<13/30,\qquad
 h=1-\rho,\qquad \frac1{2d}<\alpha<\frac1d .
\end{equation}
We use intervals of length comparable to $X^h$ at scale $X$.
The prime count requires $h>17/30$. Summability of the reconstruction
error in Section~\ref{inverse} requires $d\rho>2$. These strict
inequalities leave room precisely when $d>60/13$. Also $\alpha<h/2$.
Unless indicated otherwise, implied constants may depend on the fixed
parameters, independently of $M$ and the scales being summed.

\hd{A Gaussian transform in real dimension}\label{transform}

For $c>0$ write $d\mu_c(r)=r^{c-1}\,dr$ on $(0,\infty)$.
On the real span of $e_t(r)=e^{-\pi t r^2}$, $t>0$, set
$\T_c e_t=t^{-c/2}e_{1/t}$. The identity
\[
 \langle e_t,e_u\rangle_{L^2(\mu_c)}
   =\frac{\Gamma(c/2)}{2\pi^{c/2}(t+u)^{c/2}}
   =\langle t^{-c/2}e_{1/t},u^{-c/2}e_{1/u}\rangle_{L^2(\mu_c)}
\]
makes this a well-defined isometry. Applying it twice gives the identity.

The span is dense, both for a single measure $\mu_c$ and for
$\mu_d+\mu_{d+2}$. Indeed, let $b$ be orthogonal to every $e_n$,
$n\ge1$, for one of these measures $\mu$. The signed measure
$b e_1\,d\mu$ is finite by Cauchy--Schwarz. Its image under
$r\mapsto e^{-\pi r^2}$ has all polynomial moments zero, including
the constant moment. Polynomial approximation on $[0,1]$ makes the
image measure zero. The map is a homeomorphism onto $(0,1)$,
so $b=0$ almost everywhere. Thus $\T_c$ extends to an isometric
involution on $L^2(\mu_c)$.

Use the variable $x=Mr^d$ and write $\T$ for $\T_d$ in this variable.
Since $dx=(Md)\,d\mu_d(r)$, the transform is an isometry on $L^2(dx)$.
In particular
\begin{equation}\label{minus}
 \T g_t=t^{-D}g_{1/t},\qquad \T f_t=-f_t .
\end{equation}
For any $X>0$ put $J_X=[X,2X)$ and write $\|\cdot\|_{2,X}$ for the
unweighted $L^2$ norm there. The subscript $2$ alone refers to the
whole positive half-line with measure $dx$.

\result{10}{Lemma 2. Derivative and point values}
\begin{lemma}\label{radial}
Let $b\in L^2(dx)$ be supported on $J_Z$ and put $v=(XZ/M^2)^{1/d}$.
Then $u=\T b$ has a locally absolutely continuous representative with
\begin{align}
 \|xu'\|_{2,X}&\ll v\|b\|_2,\label{der}\\
 \sup_{X\le x\le2X}|u(x)|&\ll X^{-1/2}v\|b\|_2,\qquad
 \|u\|_{2,X}\ll\min(1,v)\|b\|_2 .\label{small}
\end{align}
\end{lemma}
\begin{proof}
In radial coordinates write $B(r)=b(Mr^d)$.
Differentiating the images of the Gaussians gives, on their span,
\begin{equation}\label{radialid}
  (\T_d B)'(r)=-2\pi r\,(\T_{d+2}B)(r).
\end{equation}
For every $B$ in both radial spaces, approximate in $L^2(\mu_d+\mu_{d+2})$.
On each compact subinterval of $(0,\infty)$ the functions on the left
before differentiation and the expressions on the right converge in
ordinary $L^2$. Testing against a smooth compactly supported function
gives \eqref{radialid} in the weak sense. This also gives the locally
absolutely continuous representative.

Since $x\partial_x=(r/d)\partial_r$, we obtain
\[
 \|xu'\|_{2,X}^2
 =\frac{4\pi^2 Md}{d^2}
 \int_{\{r:\, Mr^d\in J_X\}} r^2|\T_{d+2} B(r)|^2\,d\mu_{d+2}(r).
\]
On this region $r^2\ll(X/M)^{2/d}$. Isometry in dimension $d+2$
and the support of $B$ give
\[
 \|\T_{d+2}B\|_{L^2(\mu_{d+2})}^2
 =\int |B(r)|^2 r^2\,d\mu_d(r)
 \ll (Z/M)^{2/d}\frac{\|b\|_2^2}{Md}.
\]
This proves \eqref{der}. To recover a point value, integrate towards
infinity. On $J_W$ with $W=2^jX$, $j\ge0$, Cauchy--Schwarz gives
\[
 \int_W^{2W}|u'(x)|\,dx
 \le (2W)^{-1/2}\|xu'\|_{2,W}
 \ll X^{-1/2}v\,2^{j(1/d-1/2)}\|b\|_2 .
\]
The series converges since $d>2$. Thus $u$ has a limit at infinity,
and square integrability forces the limit to be zero. Summing from
$X$ bounds $|u(x)|$ for all $x\in[X,2X]$. Integration over $J_X$,
together with the isometry on $L^2(dx)$, proves \eqref{small}.
\end{proof}

\head{Traces at integers.}
For an absolutely continuous $u$ on a closed interval $J$ with
$1/4\le |J|\le1$, integrate $(|u|^2)'$ from a point where $|u|^2$
does not exceed its average. This gives
\begin{equation}\label{trace}
 \sup_J |u|^2
 \le |J|^{-1}\|u\|_{L^2(J)}^2+2\|u\|_{L^2(J)}\|u'\|_{L^2(J)} .
\end{equation}
For $X\ge2$ intersect $[n-1/2,n+1/2]$ with $[X,2X]$ for each
integer $n\in J_X$. The resulting intervals have disjoint interiors
and length at least $1/2$. Sum \eqref{trace} and use Cauchy--Schwarz to obtain
\begin{equation}\label{inttrace}
 \sum_{n\in J_X}|u(n)|^2
 \ll \|u\|_{2,X}^2+\|u\|_{2,X}\|u'\|_{2,X}.
\end{equation}
For $v$ large, this estimate uses just one power of the derivative
in the squared norm. That saving will determine the lower bound on $\alpha$.

\hd{Prime samples and integer values}\label{samples}

The transform uses a function up to equality almost everywhere.
The Euler product also requires its values at individual integers.
We keep these two kinds of data as separate components of a real
Hilbert space. Define $\nu$ by complete multiplicativity, with
$\nu(1)=1$ and $\nu(p)=\mathbf 1_{p>Y}\ell(p)^{-3}$. Set
\begin{equation}\label{measure}
  dm(x)=x^{2\alpha}\ell(x)^{-4}\,dx+\sum_{n\ge1}n^{2\alpha}\nu(n)\delta_n,
  \qquad \HH=L^2(dm).
\end{equation}
A continuous function in $\HH$ is always assigned its actual integer
values. For a general vector the values at positive-mass atoms are
independent coordinates. Write $\ev$ for evaluation at the unit atom.
It has norm one. The restriction $S$ to primes above $Y$ maps $\HH$
with norm at most one into the sequence space $\PP$ with norm
\[
  \|s\|_{\PP}^2=\sum_{p>Y}p^{2\alpha}\nu(p)|s_p|^2.
\]

Partition $[Y,\infty)$ into $J_X$ with $X=2^jY$, $j\ge0$. Divide each
$J_X$ into $\lceil X^\rho\rceil$ equal half-open intervals, called cells.
Each has length $H\asymp X^h$. For a cell $I$ write $\PP_I$ for its
set of primes greater than $Y$ and $N_I$ for their number.

\result{8}{Lemma 3. Mass of a cell}
\begin{lemma}\label{mass}
For all sufficiently large $M$, uniformly over all the cells,
\[
  N_I\asymp H/\ell(X),\qquad
  \sum_{n\in I}\nu(n)\ll H/\ell(X)^4,\qquad
  m(I)\ll X^{2\alpha}H/\ell(X)^4 .
\]
\end{lemma}
\begin{proof}
We use Guth and Maynard~\cite[Corollary 1.3 of the preprint]{GM}.
For fixed $\eps>0$ their prime count is asymptotic to $y/\log x$
uniformly when $x^{17/30+\eps}\le y\le x^{0.99}$. Since
$17/30<h<2/3$, it gives the first estimate. Changing endpoint
conventions and omitting a possible prime at $Y$ costs $O(1)$.
Each prime in $\PP_I$ contributes $O(\ell(X)^{-3})$ to the second sum.

Choose $0<\delta<1/4$ so small that $\rho/(1-\delta)<13/30$.
First consider composites with a prime factor $p\ge X^{1-\delta}$.
Writing $n=qp$ gives $1<q\le2X^\delta$. If $I=[A,A+H)$, the
interval for $p$ starts at $x=A/q$ and has length $y=H/q$.
The same prime count applies after division. Indeed,
\[
 \frac{\log y}{\log x}
 =1-\frac{\rho\log X}{\log(X/q)}+O(1/\log X).
\]
The error is uniform since $\log(X/q)\ge(1-\delta)\log X-\log 2$.
The limiting lower bound is $1-\rho/(1-\delta)>17/30$,
and the limiting upper bound is $h<0.99$. Thus a single positive
$\eps$ works for all $q$ once $M$ is large. The number of possible
primes is $O(H/(q\ell(X)))$. Since $\ell(p)\asymp\ell(X)$, we obtain
\[
 \sum_{\substack{qp\in I,\ q>1\\p\ {\rm prime},\ p\ge X^{1-\delta}}}
       \nu(qp)
 \ll \frac{H}{\ell(X)^4}\sum_{q>1}\frac{\nu(q)}q .
\]
The last sum is $\prod_{p>Y}(1-\nu(p)/p)^{-1}-1=o(1)$, by comparison
with the convergent series $\sum_{n\ge2}1/(n\ell(n)^3)$.

For the remaining composites, multiply the prime factors in any order
until the product $r$ first reaches $X^{\delta/2}$. The last factor
is smaller than $X^{1-\delta}$, so $r<X^{1-\delta/2}$ and
$s=n/r\ge X^{\delta/2}$. Since $\ell(rs)\le\ell(r)\ell(s)$ for
$r,s\ge1$, complete multiplicativity gives $\nu(k)\le\ell(k)^{-3}$
for every integer $k\ge1$. Consequently
$\nu(n)\le\ell(r)^{-3}\ell(s)^{-3}\ll\ell(X)^{-6}$.
There are at most $H+1$ integers in the cell. This proves the
second bound. Adding the continuous mass in \eqref{measure} gives
the third.
\end{proof}

\head{Averaging on each cell.}
For $s\in\PP$ put $\B s=0$ below $Y$ and assign the same mean
to both components on $I$ by the formula
\[
 (\B s)(x)=\frac1{N_I}\sum_{p\in\PP_I}s_p\qquad(x\in I).
\]
By Cauchy--Schwarz the squared norm on $I$ is at most
\[
  \frac{m(I)}{N_I}\sum_{p\in\PP_I}|s_p|^2
  \ll\sum_{p\in\PP_I}p^{2\alpha}\nu(p)|s_p|^2 .
\]
Hence $\B:\PP\to\HH$ is uniformly bounded. If $\mathbf e_p$ is the
sequence with a single one at $p\in I$, Lemma~\ref{mass} gives
\begin{equation}\label{column}
  \|\B\mathbf e_p\|_{\HH}=\frac{\sqrt{m(I)}}{N_I}
       \ll \frac{p^{\alpha-h/2}}{\ell(p)} .
\end{equation}
A bound on the operator norm alone would allow a large isolated prime
coefficient. We use \eqref{column} to rule this out in Section~\ref{coefficients}.

\hd{Inverting the sampling error}\label{inverse}

Start with $b\in\HH$ whose continuous component is supported on
finitely many $J_Z$ with $Z\in Y2^{\mathbb Z}$. Ignore its input
atoms and take the continuous representative $u=\T b$ given by
Lemma~\ref{radial} and linearity. Define the output, including its atoms, by
\begin{equation}\label{difference}
 (Eb)(x)=
 \begin{cases}
  -u(x), & 0<x<Y,\\[2pt]
  \displaystyle\frac1{N_I}\sum_{p\in\PP_I}u(p)-u(x), & x\in I .
 \end{cases}
\end{equation}
The difference is essential. We estimate it directly without assuming
that $\T$ acts boundedly on the whole weighted space.

\result{7}{Proposition 4. Reconstruction from prime values}
\begin{proposition}\label{error}
The operator $E$ extends to $\HH$ with $\|E\|=o(1)$ as $M\to\infty$.
For every $t>0$ one has $Ef_t=f_t-\B S f_t$ in $\HH$, including
the coordinate at one.
\end{proposition}
\begin{proof}
Restrict the continuous input to $J_Z$. Passing to the unweighted
norm costs
\begin{equation}\label{input}
  \|b\|_2\ll Z^{-\alpha}\ell(Z)^2\|b\|_{\HH}.
\end{equation}
Write $E_{X,Z}$ for the part of the output on $J_X$, including all
its atoms except the one at $x=1$. Both $X$ and $Z$ run through $Y2^{\mathbb Z}$.
We sum the operator norms, treating the unit coordinate separately.

\head{Continuous output below $Y$.}
Set $v=(XZ/M^2)^{1/d}$. By \eqref{small} and \eqref{input},
\[
 \|E_{X,Z}\|\ll X^\alpha Z^{-\alpha}\ell(Z)^2\min(1,v)\qquad(X<Y).
\]
At $Z_0=M^2/X$ the two bounds coincide. The powers of $Z$ on the
two sides are $1/d-\alpha>0$ and $-\alpha<0$. Thus
\[
 \sum_Z\|E_{X,Z}\|\ll (X/M)^{2\alpha}\ell(M^2/X)^2,\qquad
 \sum_{X<Y}\sum_Z\|E_{X,Z}\|\ll M^{-\alpha}\ell(M)^2 .
\]
Here and below one may split at a point between successive dyadic
scales. At distance $j$ scales from the split the logarithmic weight
costs at most a factor $O((1+j)^2)$ relative to its value there.
Strict geometric decay absorbs this factor.

\head{The missing value at one.}
No integer strictly between $1$ and $Y$ has positive mass.
For the unit coordinate write $v_1=(Z/M^2)^{1/d}$. Applying
\eqref{small} on $[1,2]$ gives the first estimate below. Applying
\eqref{trace} there with isometry and \eqref{der} gives the second. Thus
\[
 |u(1)|\ll v_1\|b\|_2,\qquad
 |u(1)|\ll(1+v_1)^{1/2}\|b\|_2 .
\]
After \eqref{input}, the power of $Z$ up to $M^2$ is $1/d-\alpha>0$.
Above $M^2$ it is $1/(2d)-\alpha<0$. The norm sum for this coordinate
is $O(M^{-2\alpha}\ell(M)^2)$. This is where the strict lower bound on
$\alpha$ in \eqref{params} enters.

\head{Output at or above $Y$.}
There are two useful estimates. First, for $x,p$ in the same cell,
$|u(p)-u(x)|\le\sqrt H\|u'\|_{L^2(I)}$. Multiplying its square
by the mass of the cell and summing gives
\[
 \|Eb\|_{L^2(J_X,dm)}^2
 \ll X^{2\alpha}H^2\|u'\|_{2,X}^2
 \ll X^{2\alpha} X^{-2\rho}v^2\|b\|_2^2 .
\]
Second, the squared norm of the means is bounded by
$C X^{2\alpha}\sum_{n\in J_X}|u(n)|^2$ by the calculation preceding
\eqref{column}. The same bound holds for the atomic part of $u$.
For its continuous part use isometry. From \eqref{inttrace} and
\eqref{der} the integer sum is $O((1+v/X)\|b\|_2^2)$. Combining
these estimates with \eqref{input} gives
\begin{equation}\label{high}
 \|E_{X,Z}\|\ll X^\alpha Z^{-\alpha}\ell(Z)^2
      \min\{X^{-\rho}v,\ 1+\sqrt{v/X}\}.
\end{equation}

Split the sum at $Z_*=M^2X^{d\rho-1}$, where $v=X^\rho$.
Below this scale the power of $Z$ in the first bound is $1/d-\alpha>0$.
Above it, the two powers in the second bound are $-\alpha$ and
$1/(2d)-\alpha$, both negative. At the split $\sqrt{v/X}\le1$, so
\begin{equation}\label{total}
 \sum_Z\|E_{X,Z}\|
 \ll X^\alpha Z_*^{-\alpha}\ell(Z_*)^2
 =M^{-2\alpha}X^{-\alpha(d\rho-2)}\ell(Z_*)^2 .
\end{equation}
Since $d\rho>2$, summing over $X\ge Y$ gives a bound of order
$M^{-2\alpha}Y^{-\alpha(d\rho-2)}\ell(M)^2$. In particular the sum tends to zero.

\head{Identification of the limit.}
Each block extends to $\HH$ by first projecting onto the continuous
input on $J_Z$. The blocks, including those for the unit coordinate,
are absolutely summable in operator norm. Their sum agrees with
\eqref{difference} on the dense subspace of finite continuous
truncations, vanishes on purely atomic inputs and has norm $o(1)$.
For the identity on $f_t$ we must still justify each point value in
\eqref{difference}. Ordinary $L^2$ convergence alone would leave
those values undetermined.

Fix $M,t$ and truncate the continuous part of $f_t$ to the union of
$J_{2^jY}$ for $|j|\le k$, retaining the original input atoms.
Call the resulting vector $b_k$. It converges in $\HH$ to $f_t$.
In radial coordinates the continuous truncations also converge in
$L^2(\mu_d+\mu_{d+2})$, since the two Gaussians are bounded at zero
and decrease exponentially in $r^2$ at infinity. By the two isometries
and \eqref{radialid}, the transformed truncations and their first
derivatives converge in $L^2$ on each compact subinterval of
$(0,\infty)$. The change of variables is smooth there with smooth
inverse. Applying \eqref{trace} to differences on finitely many intervals
gives local uniform convergence in $x$, with limit $-f_t$ by \eqref{minus}.

Each fixed cell contains finitely many prime samples. On it the
right side of \eqref{difference} therefore converges uniformly to
$f_t-\B S f_t$, including every atom in the cell. Below $Y$ the
convergence is uniform on compact subintervals, in particular at one.
Since $Eb_k\to Ef_t$ in $\HH$, these limits identify both components
of $Ef_t$ throughout $(0,\infty)$.
\end{proof}

\head{Reconstruction.}
For large $M$ set $\K=(I-E)^{-1}\B$. The Neumann series gives a
bounded map from $\PP$ to $\HH$. More precisely,
\begin{equation}\label{reconstruction}
  \|\K\|\ll1,\qquad \K S f_t=f_t\quad(t>0),\qquad
  \|\ev\K\|=o(1).
\end{equation}
Indeed, Proposition~\ref{error} gives $(I-E)f_t=\B S f_t$.
For the last assertion, $\B$ is zero at one, so
$\ev\K=\ev E\K$. The map thus recovers the compulsory
term in \eqref{target} with a norm tending to zero.

\hd{A single set of prime coefficients}\label{coefficients}

Identify the real dual $\PP^*$ with sequences $c=(c_p)_{p>Y}$
under the pairing $\sum_{p>Y}c_p s_p$. The corresponding norm is
\[
 \|c\|_*^2=\sum_{p>Y}\frac{|c_p|^2}{p^{2\alpha}\nu(p)} .
\]
Set $c_p=0$ for $p\le Y$. Extend $a_c(p)=c_p$ completely
multiplicatively with $a_c(1)=1$. For $b\in\HH$ and $\|c\|_*\le1/2$ set
\[
 L_c(b)=\sum_{\substack{\Omega(n)\ge2\\\nu(n)>0}}a_c(n)b(n).
\]
We omit the zero-mass coordinates, whose coefficients vanish.
The next estimate uses the same factor $\nu(p)$ at every occurrence
of a prime, including repeated occurrences in a prime power.

\result{15}{Lemma 5. The composite terms}
\begin{lemma}\label{products}
On $\|c\|_*,\|c'\|_*\le r\le1/2$ we have
$\|L_c\|_{\HH^*}\ll r^2$ and
$\|L_c-L_{c'}\|_{\HH^*}\ll r\|c-c'\|_*$.
\end{lemma}
\begin{proof}
For each integer with $\Omega(n)=k$ choose its nondecreasing tuple
of prime factors. Enlarging this set to all ordered tuples, with
repetitions allowed, bounds the squared dual norm at level $k$ by
\[
 \sum_{\substack{\Omega(n)=k\\\nu(n)>0}}\frac{|a_c(n)|^2}{n^{2\alpha}\nu(n)}
 \le \sum_{p_1,\ldots,p_k>Y}\prod_{j=1}^k
       \frac{|c_{p_j}|^2}{p_j^{2\alpha}\nu(p_j)}
 =\|c\|_*^{2k}.
\]
The equality on the right uses the product of the $k$ independent
sums. For the difference, telescope the two products in the chosen
order. Each term has one difference and $k-1$ factors from the two
sequences. The same enlargement bounds the norm of each term by
$r^{k-1}\|c-c'\|_*$. The triangle inequality costs a factor of $k$.
Summing $r^k$ and $kr^{k-1}$ over $k\ge2$ gives the two assertions.
Cauchy--Schwarz against the atomic norm of $b$ gives absolute convergence.
\end{proof}

\head{The fixed point.}
For $\|c\|_*\le1/2$ define the functional on $\PP$ by
\[
            \Phi(c)=-(\ev+L_c)\K .
\]
By \eqref{reconstruction} and Lemma~\ref{products}, on the closed ball
of radius $r\le1/2$ we have, with $C$ independent of large $M$,
\[
 \|\Phi(c)\|_*\le\|\ev\K\|+Cr^2,\qquad
 \|\Phi(c)-\Phi(c')\|_*\le Cr\|c-c'\|_* .
\]
First fix $0<r\le1/2$ with $Cr<1/2$, then choose $M$ so large that
$\|\ev\K\|\le r/2$. The contraction principle gives a fixed point
in the ball. Neither the ball nor the map involves $t$. For every
$t>0$, pairing this same fixed point with $S f_t$ yields
\[
   \sum_{p>Y}c_p f_t(p)=-(\ev+L_c)\K S f_t
       =-f_t(1)-L_c(f_t).
\]
This is \eqref{target}. Finally, applying the functional to
$\mathbf e_p$ and using \eqref{column} gives
\begin{equation}\label{individual}
 |c_p|\le(1+\|L_c\|)\|(I-E)^{-1}\|\|\B\mathbf e_p\|_{\HH}
       \ll p^{\alpha-h/2}/\ell(p).
\end{equation}
Here $\beta=h/2-\alpha>0$. Since $p>Y$ for every active prime and the
constant is uniform in $M$, we can require $M$ large enough that
$|c_p|\le1$ for every prime. It follows that $|a_c(n)|\le1$ for all $n$.

\hd{Completion and degree}\label{completion}

\begin{proof}[Proof of Theorem~\ref{main}]
Put $a(n)=a_c(n)$ for the fixed point of Section~\ref{coefficients}.
The bound $|a(n)|\le1$ implies the Ramanujan estimate and absolute
convergence of $F(s)=\sum_{n\ge1}a(n)n^{-s}$ for $\Re s>1$.
Complete multiplicativity gives, in this half-plane,
\[
 F(s)=\prod_{p>Y}(1-c_p p^{-s})^{-1},\qquad
 \log F(s)=\sum_{p>Y}\sum_{k\ge1}\frac{c_p^k}{k p^{ks}} .
\]
The logarithm converges absolutely and has coefficients of modulus at
most one. This verifies the prime-power condition with $\theta=0$.

\head{The functional equation.}
Write $\Theta(t)=\sum_{n\ge1}a(n)g_t(n)$. By \eqref{target},
$\Theta(t)=t^{-D}\Theta(1/t)$. For $t\ge1$ we have
$\Theta(t)=O_M(e^{-\kappa_M t})$ with $\kappa_M=\pi M^{-1/D}/2$.
Indeed, use half the exponent in $g_t(n)$ for this decay and sum
the remaining halves at $t=1$. For $\sigma=\Re s>1$,
\[
 \sum_{n\ge1}|a(n)|\int_0^\infty g_t(n)t^{D\sigma}\,\frac{dt}{t}
 = (M\pi^{-D})^\sigma\Gamma(D\sigma)
   \sum_{n\ge1}\frac{|a(n)|}{n^\sigma}<\infty .
\]
Integrate term by term, split at one and put $t=1/u$ in the lower integral. This gives
\begin{align}
  (M\pi^{-D})^s\Gamma(Ds)F(s)
  &=\int_0^\infty\Theta(t)t^{Ds}\,\frac{dt}{t}\notag\\
  &=\int_1^\infty\Theta(t)
       \bigl(t^{Ds}+t^{D(1-s)}\bigr)\,\frac{dt}{t} .\label{fold}
\end{align}
The last integral converges locally uniformly on the plane and
is invariant under $s\mapsto1-s$. Reality of $\Theta$ gives the
conjugate form of the functional equation with sign $+1$.

For $|s|\le R$ the last integral is bounded in modulus by a constant
depending on $M$ times
$\kappa_M^{-D(R+1)}\Gamma(D(R+1))$.
Its growth is thus at most $\exp(O_M((R+1)\log(R+2)))$.
Multiplication by $(M\pi^{-D})^{-s}/\Gamma(Ds)$ preserves entireness
and finite order, since the reciprocal gamma function is entire of
order one. This gives the continuation of $F$ required in the
definition of $\Sel$.

\head{The degree.}
For any admissible completion in Section~\ref{intro}, fix $\sigma>1$.
The Euler product ensures that $F(\sigma+it)\ne0$. Taking absolute
values in the functional equation and applying Stirling's formula gives
\[
 \frac{|F(1-\sigma+it)|}{|F(\sigma+it)|}
 \sim\left(Q^2\prod_{j=1}^r(\lambda_j |t|)^{2\lambda_j}
       \right)^{\sigma-1/2}
 \qquad (|t|\to\infty).
\]
Each pair of gamma factors has the same imaginary part
$\lambda_j t+\Im\mu_j$ on the two lines, so the exponential terms
cancel. The power of $|t|$ on the right determines $2\sum_j\lambda_j$
independently of the presentation. In \eqref{fold} the single slope is
$D$, giving degree $2D=d$.
\end{proof}

\hd{The example of degree \texorpdfstring{$11/2$}{11/2}}\label{example}
Take $d=11/2$, so the gamma factor is $\Gamma(11s/4)$. Choose
\[
   \rho=\frac25,\qquad h=\frac35,\qquad
   \alpha=\frac1{10},\qquad \delta=\frac1{20}.
\]
For a cell of length comparable to $X^{3/5}$, division by
$q\le 2X^{1/20}$ leaves a limiting exponent of at least $11/19$
relative to $X/q$. Thus the same prime estimate applies before and
after division. Table~\ref{margins} gives the margins in the argument.

\begin{table}[htb]
\centering\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{.87\linewidth}{@{\extracolsep{\fill}}llr@{}}
\hline
Estimate & Positive quantity & Value\\
\hline
Prime count on a cell & $h-17/30$ & $1/30$\\
Prime count after division & $1-\rho/(1-\delta)-17/30$ & $7/570$\\
Integration to infinity & $1/2-1/d$ & $7/22$\\
Input below the split & $1/d-\alpha$ & $9/110$\\
Trace above the split & $\alpha-1/(2d)$ & $1/110$\\
Sum over output scales & $\alpha(d\rho-2)$ & $1/50$\\
Decay at a prime & $h/2-\alpha$ & $1/5$\\
\hline
\end{tabular*}
\caption{Strict inequalities for degree $11/2$.}\label{margins}
\end{table}

\Needspace{11\baselineskip}
In particular $Z_*=M^2X^{6/5}$ in \eqref{high}. The slowly decreasing
term above this split has power $-1/110$ in $Z$. Summing first over $Z$
as in \eqref{total} gives
\[
  \sum_Z\|E_{X,Z}\|\ll M^{-1/5}X^{-1/50}\ell(M^2X^{6/5})^2 .
\]
The remaining sum over $X\ge\sqrt M$ is
$O(M^{-21/100}\ell(M)^2)$. By \eqref{individual} the prime coefficients
satisfy $|a(p)|\ll p^{-1/5}/\ell(p)$. The construction gives no numerical threshold for $M$. At $d=60/13$ the two strict restrictions on $\rho$ meet.
The argument gives no conclusion at that endpoint.

\head{Correspondence.}
I welcome questions about the proof, especially the recovery of integer
values in Proposition~\ref{error}. I am happy to discuss the argument by
email or on a mutually arranged call.

\head{Author contribution and AI use declaration.}
Bodi Shaibat directed the research and selected the result for this
paper. OpenAI Codex developed the construction and drafted the proof
in Sections~\ref{intro}--\ref{completion}, including the Gaussian
isometry, the weighted space, the error estimates and the fixed point.
ChatGPT edited and typeset this version, derived the estimate by
integration from infinity in Lemma~\ref{radial}, adapted the prime
count after division in Lemma~\ref{mass} and supplied the local
uniform convergence argument in Proposition~\ref{error}. The numerical
checks in Section~\ref{example} concern the exponents only.
The proof awaits independent specialist review.

\Needspace{11\baselineskip}
\phantomsection
\end{document}